\documentclass[11pt]{article}
\usepackage[notoc]{mypaper}
\RequirePackage{amsmath,amsthm,amsfonts,amssymb,mathrsfs}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator*{\expect}{\mathbb{E}}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\small\texttt{doi:#1}}}}
\newcommand{\EM}{\textnormal{\textsc{Exact Matching}}}
\hypersetup{pdfauthor={Karthik Gajulapalli},
  pdftitle={Deterministic Exact Matching near the Dirac Threshold and in Random Graphs}}
\title{Deterministic Exact Matching\\near the Dirac Threshold and in Random Graphs}
\author{Karthik Gajulapalli}
\date{22 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We give a deterministic algorithm for finding a perfect matching with
exactly $k$ red edges in a red-blue graph of minimum degree at least
$n/2-a$. It runs in $2^{O(a)}n^{O(1)}$ time, where $n$ is the order
of a general graph or the side size of a balanced bipartite graph.
Thus a logarithmic deficit below half permits polynomial time.
For fixed $\eta>0$, polynomial padding reduces unrestricted Exact
Matching to instances with deficit at most $n^\eta$ in either model.

For fixed $0<\varepsilon<1$, we give a deterministic algorithm
for $G(n,p)$ and $G(n,n,p)$ with $p\ge n^{-1+\varepsilon}$. It
is correct on every input and runs in polynomial expected time even
if an adversary sees the graph, adds edges, colors all edges and
chooses the target.

Both algorithms use a procedure that either solves the instance or,
after deleting a bounded number of matched pairs, finds a matching with
two exposed vertices and no short augmenting path. Near half degree
this reveals dense pieces with few exceptions. On random graphs we
use the missing edges to bound the cost of guessing partners.
\end{abstract}
\mytableofcontents

\section{Introduction}\label{sec:intro}

Let $G$ be a graph of even order $n$ and minimum degree at least
$n/2$. It has a perfect matching. For $n\ge4$, Dirac's
theorem~\cite{Dirac} gives a Hamilton cycle, and we can take alternate
edges. Now color every edge red or blue and specify an integer $k$.
Can we decide deterministically, in polynomial time, whether some
perfect matching has exactly $k$ red edges?

We show that the answer is yes even at minimum degree $n/2-O(\log n)$.
On random graphs we obtain polynomial expected time down to expected
degree $n^\varepsilon$ for every fixed $0<\varepsilon<1$.

Even a complete graph can miss every odd count. Split its vertices
into two sets of even size. Color the edges across the cut red and
the rest blue. Each red edge uses one vertex on each side, and the
remaining vertices must pair up within their own sides. Computing the
extreme red counts by weighted matching~\cite{Edmonds} leaves open
which intermediate counts occur.

Papadimitriou and Yannakakis~\cite{PY} introduced \EM.
Mulmuley, Vazirani and Vazirani~\cite{MVV} gave a randomized
polynomial-time algorithm. Using recent permanent lower bounds,
Goel~\cite{Goel} obtained deterministic subexponential time. Deterministic polynomial time remains open
for arbitrary graphs.

El Maalouly, Haslebacher and Wulf~\cite{EHW} obtained deterministic
polynomial time for several dense graph classes, including complete
multipartite graphs and graphs whose complements exclude $K_{t,t}$
for fixed $t$. At minimum degree $n/2$ the complement can still contain
a large $K_{t,t}$. Start with $K_{n/2,n/2}$ and add arbitrary
edges on the left. The right side needs every left vertex, so no
perfect matching can use any of the added edges.

\paragraph{Why half?}
The same idea lets us hide an arbitrary input. Take an instance
$F$ on $m$ vertices. Add two sets $A,B$ of $t$
vertices each. Make each vertex of $A$ universal and give each
vertex of $B$ precisely $A$ as its neighborhood. Color all new edges
blue. Every perfect matching uses all of $A$ to cover $B$, leaving
a perfect matching of $F$ with exactly the same red count. Conversely,
every perfect matching of $F$ extends. The new graph has
\[
           N=m+2t,\qquad \delta=t=N/2-m/2.
\]
Linear padding suffices for $\delta\ge cN$ at any fixed $c<1/2$.
Even $\delta\ge N/2-N^\eta$ for fixed $\eta>0$ takes only polynomial
padding, since we need just $N^\eta\ge m/2$. For a balanced bipartite
input of side size $m$, add sets $A,B$ on each side, each of size
$t$. Join each new $A$-vertex to all opposite vertices and color
the new edges blue. The same argument applies with $N$ the new
side size.

\paragraph{Concurrent work.}
We developed our approach independently of Ryuzaki's work~\cite{Ryuzaki}
on the same two questions. Both approaches use short augmenting paths to move between perfect
matchings in small steps and disjoint cycles to correct the red count.
The same padding argument appears in \cite[Proposition~3.3]{Ryuzaki}.

\section{Our Results}\label{sec:results}

All graphs are simple. Write $n$ for the order of a general graph
or the size of one side in a balanced bipartite graph with given
sides. For an integer $0\le k\le\lfloor |V(G)|/2\rfloor$, we must
find a perfect matching with exactly $k$ red edges or report that
none exists.

\begin{maintheorem}[Minimum degree]\label{thm:main}
For every integer $a\ge0$, a deterministic algorithm solves \EM\ on
graphs of minimum degree at least $n/2-a$ in time
$2^{O(a)}n^{O(1)}$. This holds in both graph models.
\end{maintheorem}

Ryuzaki~\cite[Theorem~A]{Ryuzaki} gives an $n^{O(c+1)}$ algorithm
under the more general condition $d(x)+d(y)\ge n-c$ for every
nonedge $xy$ (across the two sides in the bipartite model).
Our hypothesis implies this condition with $c=2a$. For
$a=\Theta(\log n)$, the resulting bound is quasipolynomial, while
\cref{thm:main} gives polynomial time.

The choice $c=2a$ can be tight even when every edge belongs to a
perfect matching. Join a path on $2m$ vertices to a clique on
$2m-2a-2$ vertices by all possible edges, where $m\ge a+2$. The
path endpoints are nonadjacent and each has degree $n/2-a$.
Pair consecutive path vertices and match the clique internally.
To use a specified edge between the path and the clique, match
the displaced path vertex to a second clique vertex. To use a
path edge outside the initial matching, send both displaced partners
to distinct clique vertices. In either case we can pair the remaining
clique vertices. Since the path is induced, its $m$ matching edges
admit neither shortcut in \cite[Definition~3]{EHW}. Thus the
path-shortening condition there fails for every fixed parameter
as $m$ grows.

The degree-sum condition also allows graphs of very low minimum
degree. As Ryuzaki observes, a clique on $n-1$ vertices with a pendant
vertex satisfies it with $c=1$. His question of an $f(c)n^{O(1)}$
algorithm under the full degree-sum condition~\cite[Section~6]{Ryuzaki}
remains open.

The saving in \cref{thm:main} comes from how we handle $O(a+1)$
exceptional vertices. Guessing their partners would cost $n^{O(a+1)}$.
We guess whether a vertex is matched to \emph{any} exception and
recover the pairs together (\cref{lem:private}).

\paragraph{Random graphs.}
The padding argument leaves open what happens on a typical graph
far below half degree. Take $p=n^{-9/10}$, for example. The expected
degree is about $n^{1/10}$. Here we can afford to guess partners
directly, since the graphs on which we need many guesses are rare.

For fixed $p>0$, El Maalouly, Haslebacher and Wulf~\cite[p.~33:4]{EHW}
give a deterministic quasipolynomial-time algorithm that is correct
for every coloring and target with high probability over $G(n,p)$.
Ryuzaki~\cite[Theorem~B]{Ryuzaki} gives a polynomial-time test
that accepts a random graph with high probability in both models
throughout the range of \cref{thm:full}. On every accepted graph
his algorithm runs in polynomial time for all colorings and targets.
He observes that exhaustive search on rejected graphs ensures
correctness on every input. Can we obtain polynomial expected time
as well?

\begin{maintheorem}[Random graphs]\label{thm:full}
For every fixed $0<\varepsilon<1$ there is a deterministic algorithm
for \EM, correct on every input, whose running time $T$ satisfies
\[
  \expect_G\left[\max_{H\supseteq G}\max_{\chi,k}T(H,\chi,k)\right]
    = n^{O_\varepsilon(1)}
\]
for $G\sim G(n,p)$ or $G\sim G(n,n,p)$ and $p\ge n^{-1+\varepsilon}$.
The supergraph $H$ has the same vertices and respects the given
sides in the bipartite model. The maximum ranges over all red-blue
colorings $\chi$ of $H$ and all targets $k$.
\end{maintheorem}

The maximum is inside the expectation. The adversary sees $G$ before
choosing $H,\chi,k$. The algorithm sees only $(H,\chi,k)$.
As in Gurevich and Shelah's study of Hamiltonian Path~\cite{GS},
we bound the expected time of an always-correct algorithm. Even
a small probability of exponential work can dominate the expectation.
\Cref{sec:expectation} controls that cost using \cref{thm:repair}
and the subset algorithm of \cref{sec:pieces}.

\section{Proof Overview}\label{sec:overview}

On a square with two opposite red edges and two blue edges, the perfect
matchings have red counts zero and two. Where did one go?
As \cref{fig:walk} shows, we pass through one while changing the
matching, at a moment when two vertices are exposed.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
    blueedge/.style={draw=blue!70!black,line width=1.8pt},
    rededge/.style={draw=red!75!black,line width=1.8pt},
    exposed/.style={circle,draw=black,fill=white,inner sep=2pt,line width=.7pt},
    covered/.style={circle,fill=black,inner sep=2.1pt}]
\foreach \i/\r in {0/0,1/0,2/1,3/2}{
  \begin{scope}[shift={({3.65*\i},0)}]
    \draw[blue!65!black,dashed] (0,0)--(1.45,0) (0,1)--(1.45,1);
    \draw[red!75!black,dashed] (0,0)--(0,1) (1.45,0)--(1.45,1);
    \ifnum\i<2 \draw[blueedge] (0,1)--(1.45,1);\fi
    \ifnum\i=0 \draw[blueedge] (0,0)--(1.45,0);\fi
    \ifnum\i>1 \draw[rededge] (0,0)--(0,1);\fi
    \ifnum\i=3 \draw[rededge] (1.45,0)--(1.45,1);\fi
    \foreach \v in {(0,0),(1.45,0),(0,1),(1.45,1)} \node[covered] at \v {};
    \ifnum\i=1 \node[exposed] at (0,0) {};\node[exposed] at (1.45,0) {};\fi
    \ifnum\i=2 \node[exposed] at (1.45,0) {};\node[exposed] at (1.45,1) {};\fi
    \node at (.725,-.39) {$r=\r$};
  \end{scope}
}
\foreach \i/\lab in {0/delete,1/exchange,2/close}
 \draw[->] ({3.65*\i+1.76},.5)--node[above,font=\footnotesize]{\lab}({3.65*\i+3.34},.5);
\end{tikzpicture}
\caption{The vertical edges are red. Solid edges form the matching
and $r$ is its red count. At $r=1$ the two exposed vertices (hollow)
can be paired only by adding a second red edge.}\label{fig:walk}
\end{figure}

Yuster's interpolation argument~\cite[Section~2]{Yuster} lets us walk
between any two perfect matchings this way, one alternating cycle at a time. Each step changes the red count by at
most one. A walk between perfect matchings of minimum and maximum
red count visits every intermediate count. But we may reach $k$
with two vertices exposed, and repairing the matching along a
short augmenting path can change the count again.

\paragraph{Which counts can we correct?}
For a target far from the extremes, reserve disjoint even cycles
before the walk. On each, take the pairing with fewer red edges.
Switching to the other pairing adds a known number of red edges,
the \emph{gain}. Stop just below $k$, repair and make up the deficit
with these gains. Which gains are available?

Replace each vertex of a six-cycle by $t$ independent vertices and
each edge by a complete bipartite graph between its two classes.
Color alternate blocks red and blue. Each side has $n=3t$ vertices
and every degree is $2n/3$. If one red block contributes $j$ edges
to a perfect matching, the next blue block must contribute $t-j$,
forcing the next red block to contribute $j$ again. The possible
counts are exactly $0,3,\ldots,3t$, as we see by taking $t$ disjoint
six-cycles and choosing a pairing on each. Every square has gain
zero. For $t=2$, counts zero and six occur but two and four do not.
Parity alone misses the obstruction.

This example suggests using the greatest common divisor $g$ of
the positive gains on short cycles. A basis of the perfect matching
lattice lets us test whether all perfect matchings have the same
red count modulo $g$. If two disagree, the walk between them must
encounter a failed repair. Otherwise successive repaired matchings
would differ only on short cycles, preserving the residue at every
step.

Enough disjoint copies of each gain let us correct every
multiple of $g$ in an interval wide enough to absorb the final
repair. If a gain is too rare, a bounded set of vertices meets every
short cycle of that gain. We branch on their partners and start
again without that gain.

\paragraph{Why can a repair fail?}
Consider $K_{m,m}$ with two edges $uv,vw$ added on the left. Together
with any vertex $z$ on the right, these edges give a square $uvwzu$
of gain one if $uv$ is its only red edge. Reserving either pairing
removes three left vertices and just one right vertex. Match every
remaining left vertex. Two vertices on the right stay exposed, and
no augmenting path of any length can join them. Even at minimum
degree half the order, setting aside a single square can leave a
graph with no perfect matching.

\paragraph{What a failed repair tells us.}
The procedure in \cref{thm:repair} either solves the instance or
finds a failed repair after deleting a bounded number of matched
pairs. If $x,y$ are exposed, consider the mates of the neighbors
of $x$ and the mates of the neighbors of $y$. An edge between the
two sets would give an augmenting path of length at most five.
The absence of all these edges is a statement about the graph
alone, independent of the coloring and target.

Near half degree both sets have size nearly $n/2$. In the $K_{m,m}$
example they coincide and consist of the matched vertices on
the right. In general they identify dense pieces covering all but
$O(a+1)$ vertices (\cref{sec:pieces}). Consider two exceptions
competing for a neighbor $v$. We guess whether \emph{any} exception
uses $v$. A yes marks $v$ as occupied. A no lets us reserve it
for one exception's repairs. After $O(a+1)$ guesses, we guess which
exceptions use the occupied vertices and match the two sets by
subset search (\cref{sec:branch}). Each remaining exception has
enough private neighbors to move an exposed vertex into a dense
piece. There we can finish the repair (\cref{sec:finish}), so a
second call solves each restricted instance.

On a random graph we grow disjoint alternating trees from $x$ and $y$.
An edge between their frontiers would finish the repair. If growth
stalls at $s$ vertices, listing the frontier and its few neighbors
specifies $\Omega(sn)$ edges absent even before the adversary acted.
We guess partners for the frontier and remove it, so successive lists
certify distinct missing edges. When the frontier sizes sum to $j$,
the lists certify $\Omega(nj)$ missing edges, enough to pay for
$n^{O(j)}$ guesses in expectation (\cref{sec:expectation}).

\section{A solution or a failed augmentation}\label{sec:repair}

Write $r(M)=\sum_{e\in M}\chi(e)$, where $\chi$ is the red indicator.
An augmenting path joins two exposed vertices and alternates between
edges outside and inside $M$. To \emph{repair} a matching with two
exposed vertices, flip such a path of length at most $h$. For fixed
$h$ we can try all such paths in polynomial time. If the matching
is already perfect, do nothing.

\begin{theorem}\label{thm:repair}
Fix an odd integer $h\ge5$. There is a constant $b=b(h)$ and a
deterministic polynomial-time algorithm that either solves \EM\ on $G$
or returns two matchings $D,M$. The matching $D$ covers at most $b$
vertices. In $G-V(D)$ the matching $M$ exposes exactly two vertices
and has no augmenting path of length at most $h$.
\end{theorem}

Ryuzaki~\cite[Theorems~C and~D]{Ryuzaki} solves the problem under
a promise that short augmentations exist after bounded deletions.
For bipartite graphs he also gives an algorithm that either solves
the problem or finds two sets with no edges between them. In either
graph model, \cref{thm:repair} can exhibit the failed repair itself.
The deleted vertices come in pairs matched by $D$, which lets us
track the balances of the pieces in \cref{sec:finish}.

The next observation is also used in \cite[Lemma~3.1]{Ryuzaki}.

\begin{lemma}\label{lem:repair}
Let $x,y$ be the exposed vertices in the second outcome, and take
neighborhoods in $G-V(D)$. For the mate map $m$ of $M$, the sets
\[
                 U=m(N(x)),\qquad V=m(N(y))
\]
have sizes $d(x),d(y)$ and no edge of $G$ joins $U$ to $V$.
They may overlap. In a bipartite graph with equal sides they lie
on opposite sides.
\end{lemma}
\begin{proof}
The edge $xy$ is absent, so every neighbor has a mate. The mate
map is a bijection on the matched vertices. If $u\in U$ and
$v\in V$ are adjacent and belong to different matched pairs, then
$x,m(u),u,v,m(v),y$ is an augmenting path. If $uv\in M$, use
$x,v,u,y$ instead. Both paths have length at most $h$. In a
balanced bipartite graph, deleting matched pairs preserves balance,
so $x,y$ lie on opposite sides and hence so do $U,V$.
\end{proof}

\subsection{Short cycles and residues}

Ryuzaki~\cite[Lemmas~2.2--2.4]{Ryuzaki} also uses the walk in
\cref{fig:walk}, the resulting congruence and the disjoint cycles
below. We use the walk twice. To go from one perfect
matching $P$ to another $Q$, process the alternating cycles of
$P\mathbin{\triangle}Q$ in turn. Delete one old edge of the current
cycle. From an exposed vertex follow a new edge, replacing the old
edge at its far end, until the last new edge closes the cycle.
Each step deletes at most one edge and inserts at most one.

If we repair each state on a separate copy, two successive repaired
matchings differ on at most $h+2+h$ edges. This explains our choice
of cycle length. Call an even cycle \emph{short} if it has at most
$2h+2$ edges. Its \emph{gain} is the absolute difference between the
red counts of its two alternating pairings. Put $J=h+1$. We can
list the set $S\subseteq\{1,\ldots,J\}$ of positive short-cycle
gains in polynomial time. Write $g=\gcd S$, taking $g=0$ when
$S=\varnothing$. Congruence modulo zero means equality.

El Maalouly, Steiner and Wulf~\cite[Section~4]{ESW} use a basis over
$\mathbb F_2$ to test parity. We need to test a possibly composite
modulus and, if the test fails, find two matchings that disagree.
An integral basis consisting of matchings gives both.
Ryuzaki~\cite[Section~5.3]{Ryuzaki} also uses a pair of disagreeing
matchings to find a failed repair in the bipartite case.

\pagebreak[3] 
\begin{lemma}\label{lem:residue}
Given a perfect matching $P$, in polynomial time we can certify that
every perfect matching has count congruent to $r(P)$ modulo $g$,
or exhibit a failed repair in the current graph.
\end{lemma}
\begin{proof}
We seek a perfect matching $Q$ of a different residue. For this test
only, discard edges belonging to no perfect matching by testing each
edge with ordinary matching. Each remaining connected component is
matching covered. In each component use Silina's
algorithm~\cite[Theorem~1.1]{Silina} to obtain a basis of the perfect
matching lattice consisting of perfect matching vectors. A single
edge needs only its own vector.

Compare each basis matching with the restriction of $P$ to its
component. If all agree in residue then every perfect matching of
that component agrees. Indeed, its incidence vector is an integer
combination of the basis vectors, and the coefficients sum to one
by the degree equation at any vertex. Taking red counts preserves
this combination. Summing over components proves the certificate.

Otherwise replace $P$ on one component by a disagreeing basis
matching to obtain $Q$. Restore all discarded edges and walk from
$P$ to $Q$, trying a repair on a copy of every state. If all repairs
succeed, the symmetric difference of each consecutive pair of
repaired matchings consists of short cycles. Switching along each
such cycle preserves the residue. This contradicts the choice of
$Q$, so we can return a state where the repair fails.
\end{proof}

A walk to a hypothetical solution would be of no use on a no-instance.
The basis supplies an actual destination whenever the residue test
fails.

\subsection{Reserving enough changes}

We want to stop the walk a little below the target. We do not yet
know how the last repair will change the count, so we need to cover
an entire interval of deficits in the correct residue class.

\begin{lemma}\label{lem:coins}
Suppose $S\ne\varnothing$ and we have $R=J^2+J$ copies of each
gain in $S$. Every multiple of $g$ in $[J^2,J^2+J]$ is a sum of
a subcollection of these copies.
\end{lemma}
\begin{proof}
Fix $d\in S$. In the directed graph on residues modulo $d$ we may
add any member of $S$ at each step. The residues reachable from zero
form the subgroup generated by $S$, since in a finite group repeated
addition also gives inverses. This subgroup contains the residue of
every multiple of $g$. A shortest path to the target residue uses
at most $d-1$ steps of total value at most $(d-1)J<J^2$. Add
copies of $d$ to reach the target. All terms are positive, so at
most $R$ copies in total are needed.
\end{proof}

\begin{proof}[Proof of \cref{thm:repair}]
Write $h=2t+1$. A repair removes at most $t$ edges and inserts at
most $t+1$. To reserve $R$ disjoint cycles for each of at most $J$
gains, we need at most $F=J^2R$ edges in their chosen pairings.
The deletion budget $b$ covers both the branching and these
reservations. The margin $L$ allows the red count to move by up
to $t+2$ per forced edge while leaving room for the final repair.
Set
\[
   b=(4J+2)F,\qquad L=(t+2)F+J^2+t+1.
\]
In each branch let $D_0$ be the matching already chosen, initially
empty. Work in $H=G-V(D_0)$ and write $k$ for the remaining target.

\paragraph{Targets near an endpoint.}
Compute the minimum and maximum red counts $\ell,u$ by weighted
matching. Reject the branch if no perfect matching exists or if
$k\notin[\ell,u]$. Suppose $k=\ell+d$ with $d\le L$. If attainable,
$k$ is among the $d+1$ smallest distinct counts. By El Maalouly,
Haslebacher, Taubner and Wulf~\cite[Theorem~9]{EHTW}, some set of at
most $2d$ edges then forces the minimum over perfect matchings
containing it to be $k$. Try every matching of at most $2d$ prescribed
edges, including the empty matching, and minimize on the rest.
Return a witness if the total is $k$ and reject if all choices fail.
This costs $n^{O(d+1)}$. Interchanging red and blue treats the upper
endpoint. We are left with $\ell+L<k<u-L$.

\paragraph{Rare gains.}
The following branching rule also appears in
\cite[Section~2.4]{Ryuzaki}. Compute $S$ in $H$. For each gain in turn greedily take $R$ cycles,
requiring disjointness from all cycles already taken. If we run out
while seeking gain $d$, the vertices used so far meet every short
cycle of gain $d$. Branch on all ways of matching these vertices,
including to one another. Add the chosen edges to $D_0$, subtract
their red count from $k$ and restart on the remaining graph.

The cycles taken so far cover at most $2F$ vertices. Including
their partners removes at most $4F$ vertices in this round. Gain $d$
disappears and vertex deletion creates no new cycles, so there are
at most $J$ rounds. Every solution survives in some branch and any
solution extends by the chosen pairs. A failed repair in any branch
suffices for the second outcome of the theorem. Otherwise return a
solution if any branch succeeds and reject if all branches reject.

\paragraph{Forcing the reserved pairs.}
Apply \cref{lem:residue} in $H$ to a perfect matching of count $\ell$.
A failed repair gives the second outcome with $D=D_0$. Otherwise
reject a target of the wrong residue. If $S$ is empty, equality of
all counts settles the instance.

Take the lower-count pairing on each reserved cycle, obtaining a
matching $P_0$ of at most $F$ edges. Start with a perfect matching
of count $\ell$ and force these edges one at a time. Repeat from a
perfect matching of count $u$. To force $vw$, set it aside and delete $v,w$. If they
were paired together, continue. Otherwise repair the matching on
the remaining vertices, where the former mates of $v,w$ are exposed.
On failure return this matching with $D$ consisting of $D_0$ and
the forced pairs through $vw$. Counting $vw$, at most $t+2$ edges
leave and at most $t+2$ enter, so the count moves by at most $t+2$
per forced edge.

\paragraph{Hitting the target.}
Both resulting matchings contain $P_0$. We aim to leave a deficit
of at least $J^2$ even if the final repair adds $t+1$ red edges.
Thus we stop at $k_0=k-J^2-(t+1)$. Each extreme has moved by at
most $(t+2)F$, so the choice of $L$ gives
\[
    \ell+(t+2)F < k_0 < u-(t+2)F .
\]
Walk between the two matchings outside $V(P_0)$, including the red
count of $P_0$ throughout. Each step changes the count by at most one.
Stop at $k_0$ and repair once outside $V(P_0)$. On failure return
the unrepaired matching on $H-V(P_0)$ with $D=D_0\cup P_0$. On success,
restore $P_0$ to obtain a perfect matching $P'$ of $H$. The repair
changes the red count by an integer in $[-t,t+1]$, so
\[
       J^2\le k-r(P')\le J^2+2t+1\le J^2+J .
\]
The residue certificate applies in $H$, before removing $V(P_0)$.
Thus $g$ divides the deficit. Switch the reserved pairings selected
by \cref{lem:coins} to obtain exactly $k$ red edges.

The branching rounds and reservations delete at most $4JF+2F=b$
vertices altogether, always in matched pairs. Each search has
polynomial cost for fixed $h$, including the enumeration of partners
at bounded depth.
\end{proof}

\section{What a failed repair forces near half degree}\label{sec:pieces}

At minimum degree $n/2$ in a general graph, any two exposed
vertices $x,y$ admit a short augmentation if every other vertex
is matched. If $xy$ is missing, the mates of $N(x)$ and the
vertices of $N(y)$ are two sets of size at least $n/2$ among
$n-2$ matched vertices. Their intersection gives a three-edge
augmentation. Reserving pairs can destroy this argument, as in
the $K_{m,m}$ example of \cref{sec:overview}.

Fix $h=13$ and $b=b(13)$ in \cref{thm:repair}, and put $s=a+b+1$.
The number 13 allows four edge changes to move two exposed vertices
out of the exceptional set and nine to finish inside the dense pieces.

\paragraph{Small instances.}
We will use the same subset algorithm several times. On $m$ vertices,
store the red counts of perfect matchings of every induced subgraph.
Start with count zero on the empty set. Pair the first vertex of a
nonempty set with each possible partner and add the red indicator of
that edge to each count for the remaining set. Storing a predecessor
per count lets us recover witnesses. This takes $2^m\poly(m)$ time.
If $n\le 10^6s$ we are done, since $m\le 2n$. Henceforth $n>10^6s$.
The constants here only simplify the size estimates.

\paragraph{Finding the pieces.}
Run \cref{thm:repair}. If a repair fails, \cref{lem:repair} gives
two sets $U,V$ with no edge between them. Each has at least $n/2-s$
vertices, since deleting $V(D)$ costs at most $b$ neighbors. We use
$U,V$ to partition the \emph{original} graph. We make no assumption
that the solution we seek contains $D$. The same three cases arise
under Ryuzaki's degree-sum condition~\cite[Section~3.2]{Ryuzaki}.
Here we keep the exceptional vertices for \cref{sec:branch}.

\begin{lemma}\label{lem:structure}
Given the sets $U,V$ above, we can in polynomial time put at most
$100s$ vertices in a set $X$ so that the rest has one of the forms in
\cref{fig:blocks}. Each displayed part has size within $100s$ of
$n/2$. In each specified dense piece a vertex misses at most $n/20$
possible neighbors. The edges incident to $X$ are unrestricted.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item Two dense graphs with no edges between them.
\item One dense bipartite piece $A,B$, with extra edges allowed
inside $B$.
\item Two dense bipartite pieces $A_1,B_1$ and $A_2,B_2$, with
extra edges allowed between $B_1$ and $B_2$.
\end{enumerate}
No other edges occur outside $X$. In \textup{(iii)} the two sides
contain $A_1,B_2$ and $A_2,B_1$.
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 part/.style={circle,draw=black!75,fill=white,minimum size=.8cm,inner sep=0pt},
 dense/.style={draw=black!85,line width=3.1pt},
 extra/.style={draw=black!80,thick,densely dashed}]
 \node[part,fill=blue!12] (c) at (0,0) {$C_1$};
 \node[part,fill=blue!12] (d) at (1.65,0) {$C_2$};
 \node at (.825,-.93) {(i) Two dense graphs};
 \node[part] (a) at (4,0) {$A$};
 \node[part] (b) at (5.7,0) {$B$};
 \draw[dense] (a)--(b);
 \draw[extra] (b.65) .. controls +( .45,.65) and +(.8,.23) .. (b.0);
 \node at (4.85,-.93) {(ii) One pair};
 \node[part] (a1) at (8,0) {$A_1$};
 \node[part] (b1) at (9.54,0) {$B_1$};
 \node[part] (b2) at (11.08,0) {$B_2$};
 \node[part] (a2) at (12.62,0) {$A_2$};
 \draw[dense] (a1)--(b1) (a2)--(b2);
 \draw[extra] (b1)--(b2);
 \node at (10.31,-.93) {(iii) Two pairs};
\end{tikzpicture}
\caption{Shading indicates a dense graph within a part. A solid link
indicates a dense bipartite graph. Dashed links allow arbitrary extra
edges. Once the exceptional vertices have destinations, the part
sizes determine how many extra edges a perfect matching must use.}
\label{fig:blocks}
\end{figure}

\begin{proof}
First consider a general graph. If $U,V$ are disjoint, put the
at most $2s$ vertices outside $U\cup V$ in $X$. All neighbors of
$u\in U$ lie in $U\cup X$, so $u$ misses at most
$n-|V|-\delta(G)\le 2s$ vertices there. The same holds for $V$,
giving (i).

If $w\in U\cap V$, it has no neighbor in $U\cup V$. Hence
$|U\cup V|\le n/2+a$, so the independent set $A=U\cap V$ has
size at least $n/2-3s$. Put all remaining vertices in $B$.
Each vertex of $A$ misses at most $4s$ vertices in $B$, but a
vertex of $B$ might have most of its neighbors inside $B$. Move
to $X$ those vertices of $B$ missing more than $n/20$ neighbors
in $A$. There are at most $4s|A|$ missing pairs, so at most
$80s$ vertices move. This gives (ii).

In a bipartite graph take $A_1=U$ on the left and $A_2=V$ on the
right. Put the remaining left vertices in $B_2$ and the remaining
right vertices in $B_1$. Every vertex of $A_i$ has all its neighbors
in $B_i$, so $n/2-a\le |B_i|\le n/2+s$. Thus $|A_i|\le n/2+a$
and each vertex of $A_i$ misses at most $2s$ vertices of $B_i$.
As before, move to $X$ the vertices of $B_i$ missing more than
$n/20$ neighbors in $A_i$, at most $40s$ from each $B_i$.
The only other possible edges join $B_1$ to $B_2$, giving (iii).
\end{proof}

\section{Handling the exceptional vertices}\label{sec:branch}

Ryuzaki~\cite[Section~3.2]{Ryuzaki} enumerates the edges covering
the exceptional vertices and the extra edges required by the part
sizes. To keep the exponent of $n$ independent of $a$, we need to
leave most of these choices open. Our goal is to call \cref{thm:repair}
again in a graph where a repair cannot fail. Two things could go wrong. A piece might have
too many vertices on one side, or an exposed vertex in $X$ might
have too few neighbors in its piece. We deal with these in turn.

We branch into $2^{O(s)}n^{O(1)}$ restricted instances. Every
solution we find extends to the original graph. Every original
solution survives in some branch, possibly with some pairs replaced
without changing the red count.

\subsection{Controlling the extra edges}\label{sec:extra}

Call the edges of the dense pieces in \cref{fig:blocks}
\emph{ordinary} and the edges indicated by dashed lines
\emph{extra}. Either kind can be red or blue.

In (ii) and (iii) a perfect matching uses at most $Q=500s$ extra
edges. To see this, remove its edges incident to $X$ together with
their endpoints. Each remaining $A$-part must match into its own
$B$-part. The two part sizes differed by at most $200s$ to begin
with, and we removed at most $100s$ vertices outside $X$. An extra edge uses two surplus vertices of $B$ in
(ii) or one from each $B_i$ in (iii).

Greedily build a maximal matching $W$ of extra edges. If
$|W|\le 2000s$, put all its endpoints into $X$. They meet every
extra edge, leaving only ordinary edges outside $X$ and at most
$4100s$ exceptions. Otherwise keep $W$ for use in repairs. In this
case there are still at most $100s$ exceptions. Form (i) needs no
such step. Call the vertices outside the resulting $X$ the
\emph{core}, and write $t=|X|$.

\paragraph{Destinations.}
Guess the subset of $X$ matched internally and its red count.
Use the subset algorithm of \cref{sec:pieces} to realize that count
or discard the guess. Remove those vertices, subtracting the count
from the target. Forbid all other edges between exceptions.
For each remaining exception choose the one core part in which
its partner lies and forbid its edges to other parts. This costs
at most four choices per vertex. Discard a branch if an exception
has no allowed edge.

In (i) assign each exception to its chosen piece and require each
piece to have even order. In (ii) and (iii) assign each exception
to the part \emph{opposite} the one chosen for its partner. All
retained edges incident to exceptions are now ordinary.

In (ii) and (iii) the surplus of $B$-vertices determines the
required number $q$ of extra edges. Include the assigned exceptions
in the part sizes.
\[
   \text{(ii)}\quad 2q=|B|-|A|,
   \qquad
   \text{(iii)}\quad q=|B_1|-|A_1|=|B_2|-|A_2|.
\]
Discard inconsistent sizes, nonintegral $q$, or $q\notin[0,Q]$.
If no extra edges remain, require $q=0$.

Why distinguish small values of $q$? A second call to
\cref{thm:repair} may remove up to $b$ vertices in matched pairs.
If it removes more than $q$ extra edges, the surplus becomes a
deficit. So when $q\le b$, enumerate all matchings of $q$ extra
edges. In each branch remove their endpoints, subtract their red
count from the target and forbid all other extra edges. This is
polynomial since $b$ is constant. We are left with balanced pieces
without extra edges, or with $q>b$ and $|W|>2000s$.

\subsection{Guessing who is occupied}\label{sec:private}

Up to $t$ exceptions still need partners. Guessing a partner for
each costs $n^{O(t)}$. For a repair, all we need is a short list
of neighbors for each exception that no other exception can use.
These neighbors remain free to match other core vertices.

\begin{lemma}\label{lem:private}
In $2^{O(t)}n^{O(1)}$ time we can branch so that every remaining
exception has a list of $b+2$ distinct core neighbors. The lists
are disjoint and no exception is adjacent to a vertex on another's
list. Every solution survives in some branch, up to a change of
matching on the removed vertices that preserves the red count.
Only ordinary pairs are removed.
\end{lemma}
\begin{proof}
Fix an unknown solution to explain the guesses. Scan the exceptions
in order, building a list for each. For the current exception take
a core neighbor that has never been inspected for any list.
Is this vertex matched to \emph{any} exception in the solution?
A yes places it in a set $P$ of occupied vertices. A no places it
on the current list. Stop at $b+2$ entries or when there are no
uninspected neighbors left.

A yes need not name the partner. For example, two exceptions may
both see a vertex $v$. If the first inspects $v$ and the second uses
it, the right answer at the first inspection is still yes.

Branch on both answers, cutting off a branch once $|P|>t$.
We inspect each vertex at most once, so a surviving branch has
at most $t$ yes answers and at most $(b+2)t$ no answers.
On the branch consistent with the solution, the partner of any
exception with an incomplete list must belong to $P$. Indeed, every
neighbor of that exception has been inspected and a vertex on any
list was declared free of exceptional partners.

Guess the subset $Y$ of exceptions matched to $P$. Require
$|Y|=|P|$ and include all exceptions with incomplete lists.
Run the subset algorithm on the bipartite graph between $Y$ and
$P$, which has at most $2t$ vertices. Branch on the attainable red
counts of its perfect matchings. Record a witness, subtract its red
count and remove $Y\cup P$. Any witness with the right count works,
since all these vertices leave together.

Each remaining list is full and disjoint from $P$. Delete the edges
from its entries to all other exceptions. This preserves the solution
on the consistent branch, since none of the listed vertices was
matched to an exception. Conversely, any solution extends by the
recorded pairs. The binary tree, subset choices and subset
computations together cost $2^{O(t)}n^{O(1)}$ for fixed $b$.
\end{proof}

We guess which vertices are occupied, leaving the choice of a
bijection between $Y$ and $P$ to the subset algorithm. This is why we can handle $t$ exceptions with $2^{O(t)}$ choices
even when each has linearly many neighbors.

Each removed pair lies inside one piece and preserves its parity
or its side difference. When $q>b$, at most $t$ vertices of the
original matching $W$ have been removed so far.

\section{Thirteen changes suffice}\label{sec:finish}

We now rule out a failed repair in every branch of \cref{sec:branch}.
The matching $D$ in the next lemma can be \emph{any} matching the
second call to \cref{thm:repair} might set aside. A piece includes
its assigned exceptions unless we explicitly restrict it to the core.

\begin{lemma}\label{lem:thirteen}
In a remaining branch delete the endpoints of any matching $D$
covering at most $b$ vertices. Every matching $M$ exposing exactly
two vertices in the remaining graph admits an augmenting path of
length at most $13$.
\end{lemma}
\begin{proof}
Only the length of the augmenting path matters here. Whatever
the red count, a short path rules out the second outcome of
\cref{thm:repair}. We construct a perfect matching by inserting
or deleting at most $13$ edges in total. Its symmetric difference with $M$ then contains the required
augmenting path.

\paragraph{Moving the holes into the core.}
Call an exposed vertex a hole. If a hole is an exception $x$, at
least two of its $b+2$ listed neighbors survive the deletion.
At most one is the other hole. Choose a matched neighbor $v$ on
the list. Its mate $w$ is a core vertex, since other exceptions
cannot use $v$ and $x$ is exposed. Replace $vw$ by $xv$. Now $w$
is the hole. Repeat for the other hole if necessary. This costs
at most four edge changes. It is harmless if $vw$ was extra.
We count the extra edges afresh after the moves.

Set aside all current pairs incident to exceptions, leaving two
core holes. These pairs are ordinary, so they preserve the parity
of each piece in (i) and the side differences in (ii) and (iii).
Thus in (i) both pieces still have even order. In (ii) and (iii)
only the extra edges in $D$ affect the required number of extra
edges, which is now
\[
       q'=q-\bigl|\{e\in D:e\text{ is extra}\}\bigr|,
\]
where we set $q=0$ after enumerating and removing a small set of
extra edges. Thus $q'=0$ with no extra edges available, or
$0<q'\le Q$ when $q>b$.

\paragraph{A local operation.}
As in the proof of \cite[Lemma~3.2]{Ryuzaki}, two holes in one dense graph, or on opposite sides of one dense
bipartite piece, can be joined using at most three edge changes.
Consider the matched ordinary core edges $uv$ in the piece. In a
bipartite piece take $u$ on the side opposite the first hole.
Otherwise orient each edge arbitrarily. We want the first hole to
see $u$ and the second to see $v$. Each hole rules out at most
$n/20$ candidates. Replace a suitable $uv$ by the two edges to the
holes.

To count candidates, recall that $n>10^6s$. Each part began within $100s$
of $n/2$. Moving the endpoints of $W$ into $X$ costs at most
$4000s$ vertices when this step occurs. Enumerating extra edges
removes at most $2b$ vertices. The occupied set, the pairs set
aside for exceptions and the deletion of $D$ cost at most $2t+b$
further core vertices. Each part therefore retains at least $n/3$
vertices. In (i) at least $(n/3-2)/2$ matched edges are available.
In the bipartite cases below at most two $A$-vertices are exposed,
and every other $A$-vertex is matched by an ordinary edge. Even
after excluding ten prescribed vertices we have more than $n/10$
candidate edges before testing adjacency to the holes. The two
tests together exclude at most $n/10$, so we can perform the
operation twice with disjoint internal pairs.

\paragraph{Balancing the holes.}
In (i) both holes are in the same piece by parity, so one local
operation suffices. In the other forms let $m$ count the extra
edges currently matched. Write $u_i,v_i$ for the numbers of holes
in $A_i,B_i$, omitting subscripts in (ii). Counting matched vertices
on the two sides gives
\[
     \text{(ii)}\quad 2m=2q'+u-v,
     \qquad
     \text{(iii)}\quad m=q'+u_i-v_i\quad(i=1,2).
\]
In (iii) the two differences $u_i-v_i$ must agree. With only two
holes this leaves the same three possibilities as in (ii).

\begin{itemize}[leftmargin=1.5em,itemsep=3pt]
\item If $m=q'$, the holes are opposite each other in one piece.
Apply the local operation once.
\item If $m=q'+1$, both holes are in $A$-parts, one in each piece
in (iii). Remove one matched extra edge. This creates two $B$-holes,
one for each $A$-hole in its own piece. Use two local operations,
for at most $1+2\cdot3=7$ changes.
\item If $m=q'-1$, both holes are in $B$-parts, one in each piece
in (iii). We need an unused extra edge with both endpoints currently
matched by ordinary core edges. Such an edge exists in $W$.
Indeed $q'>0$, so $|W|>2000s$ and $t\le100s$. At most $2t+b$
vertices are unavailable through the occupied set, the pairs set
aside and $D$. Avoid also the two holes and at most $2Q$ endpoints
of matched extra edges. Since $W$ is a matching, this excludes at
most $2t+b+2+2Q<2000s$ of its edges. Remove the two matching edges
at the endpoints of the chosen edge and insert it. This creates
two $A$-holes, which we pair with the original $B$-holes by two
local operations.
The cost is at most $3+2\cdot3=9$ changes.
\end{itemize}
Restore the pairs set aside. The total is at most $4+9=13$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
If the first call to \cref{thm:repair} returns an obstruction, use
\cref{lem:structure} to partition the graph and branch as in
\cref{sec:branch}. By \cref{lem:thirteen} a second call to
\cref{thm:repair} must solve each remaining instance. Extend a
successful matching by its recorded pairs, or reject if every
branch rejects. The choices preserve every attainable target.

For $t\le4100s$ exceptions, the choice of an internally matched
subset and the assignment of destinations take $2^{O(t)}$ choices.
The red counts contribute a polynomial factor. Enumerating at most
$b$ extra edges costs $n^{O(b)}$, and \cref{lem:private} costs
$2^{O(t)}n^{O(1)}$ per resulting branch. Each second call takes
polynomial time. Since $s=a+b+1$ and $b$ is constant, the total
time is $2^{O(a)}n^{O(1)}$.
\end{proof}

\section{Short augmenting paths in random graphs}\label{sec:expectation}

Ryuzaki~\cite[Lemma~4.1]{Ryuzaki} grows two disjoint alternating
trees and joins their frontiers. Here we must also pay for the cases
in which growth stalls. In a related bipartite algorithm,
Ryuzaki~\cite[Sections~4--5]{RyuzakiBip} uses successive deletions to
find a set $A$ with small $|N(A)|-|A|$. Here the deletion history
identifies missing edges in the original random graph.

\begin{proof}[Proof of \cref{thm:full}]
We want each frontier to reach linear size in a constant number
of rounds with growth factor $r$ well below $np$. Fix an integer $L>1/\varepsilon$
and set, using the original $n$ throughout,
\[
 h=4L+1,\quad b=b(h),\quad r=\lfloor(n/64)^{1/L}\rfloor,\quad
 q=r^L\sim n/64.
\]
Use subset search (\cref{sec:pieces}) for bounded $n$, so we may assume
$r\ge b+2$. On the current graph $F$, initially $H$, reject odd order
or a target outside $[0,|V(F)|/2]$. Run \cref{thm:repair}. Return its
answer unless it gives matchings $D,M$ with $x,y$ exposed in $F-V(D)$.

\paragraph{Growing the frontiers.}
Start at $\{x\},\{y\}$. In each of $L$ rounds extend the frontier
from $x$ and then the one from $y$. From a frontier $S$ of size $s=r^i$, choose
$rs$ unused pairs of $M$ meeting the neighborhood of $S$. Enter
each pair from a neighbor in $S$ and follow its matched edge.
The far endpoints form the next frontier. One parent can serve many
pairs. Break ties by vertex order. A pair used by either search is
unavailable to both. Thus paths are simple and the two trees are
disjoint. In the bipartite model, deleting matched pairs preserves
balance and the frontiers stay on opposite sides.

If we run out of pairs, keep that $S$. Every neighbor of $S$ in $F$ lies
in $V(D)$, among the roots or in a used pair, including the partial
round. Hence $S$ has at most $b+2+4\sum_{j=1}^{i+1}r^j\le9rs\le9q$
external neighbors. If both frontiers reach size $q$, no edge joins
them. Such an edge would lie outside $M$ and join two disjoint alternating
paths of length $2L$, giving a forbidden augmentation of length $4L+1$.
Keep either frontier as $S$. Then $s=q$.

\paragraph{Guessing partners.}
Keep a running total along each branch, starting at zero. Add $s$
and, if the total reaches or exceeds $q$, finish by subset search.
Otherwise try all assignments of partners to $S$ in $F$. Keep those
that give a matching $P$ covering $S$, counting edges inside $S$ once.
Delete $V(P)$, subtract the red count of $P$ and recurse. Neither $D$
nor $M$ constrains $P$. Every solution survives in some branch and
each witness extends by $P$.

\paragraph{Counting missing edges.}
Each step removes at most $2s$ vertices, so fewer than $2q$ are gone
before any step. List $S$ and its external neighborhood in $F$. This
takes $O(rs)$ labels and leaves at least $q$ unlisted vertices, on
the opposite side in the bipartite model. At a stall,
$n-2q-s-9q\ge q$. When $s=q$, even $2n=O(rs)$ and the other frontier
is unlisted.

Let $J=J(G)$ be the largest total over all branches and adversarial
choices. If $J=j>0$, record along a maximizing branch these lists
and the pairs removed to continue, using $O(rj)$ labels and separators.
Earlier removals determine the surviving vertices, so the record
specifies at least $sq$ missing edges per step. They are distinct
across steps since each earlier $S$ is gone. Each $F$ is induced in $H\supseteq G$, so
all these edges must be absent in $G$. By independence, the probability
that \emph{some} adversary realizes a fixed record is at most $(1-p)^{qj}$.
Since $r\log n=o(n^\varepsilon)$ and $pq=\Omega(n^\varepsilon)$,
a union bound gives
\[
 \Pr[J=j]\le(2n)^{O(rj)}e^{-pqj}\le e^{-\Omega(n^\varepsilon j)}.
\]
With at most $(2n)^s$ assignments per step, induction gives at most
$(2n)^J$ leaves, including invalid guesses. The depth is at most $J+1$.
At the cutoff $J\ge q=\Theta(n)$, so subset search costs $2^{O(J)}$.
The maximum time is at most $n^{O_\varepsilon(1)}n^{cJ}$ for a constant $c$,
and
\[
   \expect_G[n^{cJ}]
   \le 1+\sum_{j\ge1} n^{cj} e^{-\Omega(n^\varepsilon j)}
   = 1+o(1). \qedhere
\]
\end{proof}

\section{Two open questions}\label{sec:open}

Can we solve \EM\ in polynomial time when $\delta\ge n/2-(\log n)^2$?
In \cref{lem:structure} only $O((\log n)^2)$ vertices are exceptional.
Can we account for their contribution to the red count without
enumerating how they use the dense pieces?

Can we retain the guarantee of \cref{thm:full} at $p=C\log n/n$?
For fixed $L$, the first step of \cref{sec:expectation} already needs
$\Theta(n^{1/L})$ neighbors, far more than the expected degree.

Short cycles can also miss a change of parity far from both extremes.
Fix $h$, take $8\mid n$ and split the vertices of $G(n,p)$ into equal
halves. For large constant $C$, with high probability each half has
a Hamilton cycle~\cite{Posa}. In the full graph the expected number
of edges on cycles of length at most $2h+2$ is at most
$\sum_{j=3}^{2h+2}j(np)^j=o(n)$. Thus with high probability some
edge $e$ of the first Hamilton cycle lies on no such cycle.
Label both Hamilton cycles periodically $0011$, placing $e$ on a
$00$ pair. Color $e$ and all edges between unlike labels red, the
rest blue. The alternating pairings give counts $1,n/4$ on the
first cycle and $0,n/4$ on the second. Thus $1,n/4,n/4+1,n/2$ all
occur. Yet every short cycle avoids $e$ and changes labels an even
number of times, so every short gain is even. Can we use longer cycles
to make such corrections in polynomial time?

\section*{Research history and use of AI}
In November 2026, I was investigating whether one could derandomize
the special cases of polynomial identity testing that arise in
algorithms for Exact Matching. Working with Astra~6.2, I explored how
the independence number of a graph affects the complexity of Exact
Matching. This led me to ask what a minimum-degree bound alone could
guarantee, even when the graph has a large~independent~set.

I used GPT-6.3 Astra to review a December draft. I later used OpenAI
Codex to help develop and simplify the proof for sparser random graphs
in \cref{sec:expectation}, check arguments, run small computational
tests, compare related work and revise the exposition. I take
responsibility for the results and~any~errors.

I had planned to wait until the full manuscript was ready before
posting a preprint. My draft of 16 December contained the minimum-degree
theorem and an earlier version of the random-graph theorem. Learning
of Yuya Ryuzaki's concurrent work~\cite{Ryuzaki} prompted me to share
this~version~now.

\begingroup
\small
\raggedright
\bibliographystyle{alpha}
\bibliography{refs}
\endgroup
\end{document}